\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{newtxtext,newtxmath,microtype}
\usepackage[width=154mm,height=242mm,includefoot]{geometry}
\usepackage{needspace}
\usepackage{float}
\usepackage{tikz}
\usepackage{caption}
\usepackage{enumitem}
\usepackage{hyperref}
\newcommand{\papertitle}{External Partial Difference Families and AMD Codes}
\hypersetup{hidelinks,
 pdfauthor={Hiro Nakanishi},
 pdftitle={\papertitle}}
\setlist[enumerate]{leftmargin=2em,label=\textup{(\roman*)},itemsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\A}{\mathcal A}
\newcommand{\card}[1]{\lvert#1\rvert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\usepackage{booktabs}
\newcommand{\Dec}{\operatorname{Dec}}
\newcommand{\es}{\varepsilon_{\mathrm{s}}}
\newcommand{\ew}{\varepsilon_{\mathrm{w}}}

\newcommand{\unif}{P^{\mathrm{unif}}}
\newtheorem*{corollary}{Corollary}
\begin{document}
\setlength{\abovedisplayshortskip}{4pt plus 2pt}
\setlength{\belowdisplayshortskip}{9pt plus 3pt minus 2pt}
{\centering
{\Large\bfseries \papertitle\par}
\vspace{12pt}
Hiro Nakanishi\\[2pt]
{\small\href{mailto:quantumsity@protonmail.com}{\texttt{quantumsity@protonmail.com}}}\par}

\begin{abstract}
We answer Open Problem~6.3 of Huczynska and Johnson with distinct external multiplicities. For every odd $n\ge3$, we construct a two-block external partial difference family (EPDF) in $\Z_{n^2}$ that is not a disjoint partial difference family (DPDF). For each fixed $s\ge3$, infinitely many finite affine planes admit pairs of $s$-block EPDFs with identical parameters and distinct positive external multiplicities. Exactly one member of each pair is a DPDF.

We remove zero from sets closed under negation that tile the group in pairs and count differences by source block. For the resulting algebraic manipulation detection codes, fixing the decoder makes uniform encoding optimal for the strong error and for the weak error under every prior. Both minima equal $(s-1)/(n-1)$ for $s$ blocks of size $n-1$. We give a rank criterion for uniqueness in the strong model. For the graph of $x^{(q+1)/2}$ over $\F_q$, $q\equiv1\pmod4$, with any nonempty selection of admissible lines, any departure from uniformity on a block strictly increases the worst-case error for its message. We verify this result in Lean.
\end{abstract}

\section{Introduction}
How much do differences between blocks tell us about differences within them? Let $S$ be the union of disjoint blocks in a finite abelian group. In an external partial difference family (EPDF), the number of representations of $g\ne0$ as a difference across blocks depends only on whether $g\in S$. A disjoint partial difference family (DPDF) imposes the same condition within blocks.

Huczynska and Johnson \cite[Example~5.2 and Open Problem~6.3]{HJ24} gave EPDFs that are not DPDFs in groups of orders $9$ and $13$ and asked for an infinite family. We retain distinct external multiplicities. Adjoining zero to both blocks in $\Z_9$ reveals a tiling (Figure~\ref{fig:tiling}).

\begin{theorem}\label{thm:main}
In each case below there is an EPDF that is not a DPDF. The union of its blocks generates the group.
\begin{enumerate}
\item For every odd integer $n\ge 3$, the group $\Z_{n^2}$ admits an $(n^2,2,n-1,0,2)$-EPDF.
\item For every prime power $q\equiv1\pmod 4$ and integer $2\le s\le(q+1)/2$, the additive group of $\F_q^2$ admits a $(q^2,s,q-1,(s-1)(s-2),s(s-1))$-EPDF.
\end{enumerate}
\end{theorem}

For each fixed $s\ge3$, part~\textup{(ii)} gives infinitely many examples with distinct positive external multiplicities by taking $q=5^e$ for all sufficiently large $e$. We remove the origin from the graph of $x^{(q+1)/2}$ and from $s-1$ lines through the origin. Replacing the graph by another line gives a DPDF with the same EPDF parameters.

In an algebraic manipulation detection (AMD) code, each block represents a message. Two $(16,2,3,0,2)$-EPDFs in the same group yield minimum strong errors of $1/3$ and $2/3$ (Section~\ref{sec:families}). The EPDF parameters count differences across all messages. Keeping track of the source message lets us prove that uniform encoding is optimal for each of our fixed decoders (Theorem~\ref{thm:minimax}).

Can a nonuniform encoder attain the same strong error? Counting offsets shared by two points rules this out when the block size $n-1$ exceeds $(s-1)(s-2)$ (Theorem~\ref{thm:unique}). In~\textup{(ii)}, uniqueness holds for every choice of the $s-1$ admissible lines throughout the range $2\le s\le(q+1)/2$ (Theorem~\ref{thm:subsets}). In suitable coordinates, offsets whose coordinates lie in opposite square classes avoid all the blocks.

\section{Preliminaries}\label{sec:prelim}
Let $G$ be a finite abelian group of order $v$, written additively, and let
$G^*=G\setminus\{0\}$. For $X,Y\subseteq G$, write $X-Y=\{x-y:x\in X,\ y\in Y\}$.

Let $\A=\{A_1,\ldots,A_s\}$ consist of disjoint $k$-subsets of $G^*$.
Put $S=\bigcup_{i=1}^s A_i$ and $U=G^*\setminus S$. For each $g\in G^*$,
define the internal and external multiplicities of $g$ by
\[
\begin{aligned}
 I(g)&=\sum_{i=1}^{s}\card{\{(x,y)\in A_i\times A_i:x-y=g\}},\\
 E(g)&=\sum_{\substack{1\le i,j\le s\\i\ne j}}
          \card{\{(x,y)\in A_i\times A_j:x-y=g\}}.
\end{aligned}
\]
The first sum counts ordered pairs within a block. The second counts pairs from distinct blocks, with $(i,j)$ and $(j,i)$ counted separately. Following \cite[Definition~2.1]{HJ24}, we call $\A$ a
$(v,s,k,\lambda,\mu)$-EPDF if
\[
 E(g)=\begin{cases}\lambda&g\in S,\\ \mu&g\in U.\end{cases}
\]
Replacing $E$ by $I$ gives the definition of a $(v,s,k,\lambda,\mu)$-DPDF.
The internal and external parameters need not agree. To show that $\A$ is not a DPDF for \emph{any} choice of internal parameters, it suffices to find two elements of $S$ with different values of $I$. Counting all ordered pairs from distinct blocks in two ways gives \cite[Lemma~2.2]{HJ24}
\begin{equation}\label{eq:total}
 s(s-1)k^2=\lambda sk+\mu(v-1-sk).
\end{equation}

Two subsets $X,Y$ containing zero \emph{tile} $G$ if every $g\in G$
has exactly one expression $g=x+y$ with $x\in X$, $y\in Y$ \cite{Dinitz}.
If $-Y=Y$, we can equivalently require a unique representation $g=x-y$.

\subsection*{Algebraic manipulation detection codes}
To send message $i$, the encoder draws a codeword $X$ from a distribution $P_i$ on $A_i$. The decoder $\Dec$ returns $j$ for inputs in $A_j$ and rejects all inputs outside $S$ by returning $\bot$. The decoder still accepts points of probability zero. Without observing $X$, the adversary chooses a nonzero offset $\delta\in G$. The probability that the decoder accepts $X+\delta$ as a different message is
\[
 p_i(\delta)=\Pr_{X\sim P_i}[X+\delta\in S\setminus A_i].
\]
For $P=(P_1,\ldots,P_s)$ and a prior $\nu$ on the messages, define
\begin{equation}\label{eq:game}
 \es(P)=\max_{i,\delta\ne0}p_i(\delta),\qquad
 \ew(P;\nu)=\max_{\delta\ne0}\sum_{i=1}^s\nu_i p_i(\delta).
\end{equation}
In the strong AMD model, the adversary knows the message and may choose the offset accordingly. In the weak model, the adversary chooses a single offset for all messages. The second expression extends the usual weak AMD error to arbitrary priors.

\section{Related work}
Huczynska and Johnson \cite{HJ23} introduced DPDFs and EPDFs. Since $I(g)+E(g)$ counts all differences in $S$, an EPDF is a DPDF exactly when $S$ is a partial difference set \cite[Theorem~2.6]{HJ24}. They constructed infinitely many DPDFs that are not EPDFs \cite[Proposition~5.1]{HJ24}.

Open Problem~6.3 asks for infinitely many EPDFs that are not DPDFs. If $\lambda=\mu$ is allowed, translate the blocks of \cite[preprint, Example~2.2]{PS} by $2$ in $\Z_{k^2+1}$ for $k\ge3$. This gives $A=\{2,\ldots,k+1\}$ and $B=\{2+jk:1\le j\le k\}$, both avoiding zero. The differences from $A$ to $B$ cover $1,\ldots,k^2$ once, so $\lambda=\mu=2$. The cyclic gaps in $B$ are at least $k$. Hence $I(1)=k-1$ and $I(2)=k-2$, although $1\in B$ and $2\in A$. Theorem~\ref{thm:main} gives \emph{proper} EPDFs, i.e., $\lambda\ne\mu$ \cite[Definition~1.3]{HJ23}.

Before zero is removed, our sets form a non-disjoint pairwise strong external difference family of multiplicity one \cite[Definition~2.6]{HH}. Huczynska and Hume \cite[Theorem~4.12(ii)]{HH} remove the identity from subgroups in a group partition. We allow other sets and characterize the DPDF property when one set is a subgroup (Proposition~\ref{prop:internal}).

Huczynska and Kalayc{\i} \cite[Section~5]{HK} study ordinary and relative EPDFs. Shao and Mishima \cite[Theorems~IV.6 and IV.8]{SM} characterize equality of the external multiplicities in a cyclotomic construction. We use results on directions \cite{Ball,Cs} to compare our construction with the lines in \cite[Theorem~4.9]{HJ23}.

\Needspace{10\baselineskip}
\subsection*{External differences and AMD codes}
Cramer et al.~\cite{C} introduced AMD codes. Paterson and Stinson~\cite{PS} characterized optimal AMD codes in terms of external differences. They also showed that maximizing the weak error over all priors gives the strong error, $\max_\nu\ew(P;\nu)=\es(P)$ \cite[preprint, Theorem~1.10]{PSSplit}. We fix the decoder of Section~\ref{sec:remove} and minimize $\ew(P;\nu)$ separately for each prior $\nu$. Uniform encoding attains all these minima. We then ask when it uniquely minimizes $\es(P)$.

For distinct blocks $A_i,A_j$ and $\delta\in G$, write
\[
 C_{ij}(\delta)=\card{\{x\in A_i:x+\delta\in A_j\}}
 =\card{\{(x,y)\in A_i\times A_j:y-x=\delta\}}.
\]
Thus $C_{ij}$ counts moves from $A_i$ to $A_j$. For $\delta\ne0$, interchanging the indices gives $E(\delta)=\sum_{i\ne j}C_{ij}(\delta)$. Under uniform encoding within each block,
\begin{equation}\label{eq:bridge}
 p_i(\delta)=\frac{1}{k}\sum_{j\ne i}C_{ij}(\delta),
 \qquad
 \frac1s\sum_{i=1}^s p_i(\delta)=\frac{E(\delta)}{sk}.
\end{equation}
The first equality uses the disjointness of the blocks. For an EPDF with $S,U$ nonempty, the weak AMD error under a uniform prior is $\max\{\lambda,\mu\}/(sk)$. To find the strong error we need the individual row sums.

For example, take $s=3$ in Section~\ref{sec:remove} and set the diagonal of $(C_{ij}(\delta))$ to zero. Two cases illustrate the distinction.
\[
 \delta\in A_2:\quad
 \begin{pmatrix}0&0&1\\0&0&0\\1&0&0\end{pmatrix}
 \qquad\qquad
 \delta\in U:\quad
 \begin{pmatrix}0&1&1\\1&0&1\\1&1&0\end{pmatrix}.
\]
On the left the row sums are $1,0,1$. On the right all three row sums reach their maximum of $2$ at the same offset. For general $s$, this observation lets us evaluate \eqref{eq:game} for every prior.

\section{Removing zero from each set}\label{sec:remove}
Consider the two blocks in $\Z_9$ from \cite[Example~5.2(i)]{HJ24},
\[
 A_1=\{1,8\},\qquad A_2=\{3,6\}.
\]
Adjoining zero to each gives a complete set $T_1=\{-1,0,1\}$ of
representatives modulo $3$ and the subgroup $T_2=\{0,3,6\}$ of order $3$.
Translating $T_1$ by each element of $T_2$ gives the three rows in Figure~\ref{fig:tiling}. Together they cover each residue exactly once, so $T_1$ and $T_2$ tile $\Z_9$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,
  arc0/.style={line width=.95pt},
  arc3/.style={line width=.95pt,dash pattern=on 4pt off 2.4pt},
  arc6/.style={line width=1.25pt,line cap=round,dash pattern=on 0pt off 3pt}]
\foreach \shift in {0,3,6}{
 \pgfmathsetmacro{\start}{90-40*\shift+55}
 \draw[arc\shift] (\start:2.15) arc (\start:\start-110:2.15);
 \foreach \k in {-1,0,1}{
  \pgfmathtruncatemacro{\g}{mod(9+\shift+\k,9)}
  \node at ({90-40*\g}:1.79) {$\g$};
 }
}
\node at (0,0) {$\Z_9$};
\begin{scope}[xshift=5.6cm,x=1.16cm,y=1cm]
 \foreach \col/\val in {0/8,1/0,2/1}{
   \node at (\col,1.56) {$\val$};
 }
 \node at (-1.25,1.56) {$x\in T_1$};
 \draw[thin] (-2.86,1.23)--(2.5,1.23);
 \foreach \offset/\row in {0/.74,3/-.17,6/-1.08}{
   \draw[arc\offset] (-2.76,\row)--(-2.03,\row);
   \node at (-1.25,\row) {$T_1+\offset$};
   \foreach \k in {-1,0,1}{
     \pgfmathtruncatemacro{\g}{mod(9+\offset+\k,9)}
     \node at (1+\k,\row) {$\g$};
   }
 }
\end{scope}
\end{tikzpicture}
\caption{The three translates partition $\Z_9$. Each arc and its corresponding row share a line style. For example, the unique representation of $2$ is $8+3\equiv2\pmod9$.}\label{fig:tiling}
\end{figure}

Since $-T_2=T_2$, replacing sums by differences preserves uniqueness.
Removing zero from both sets leaves just $2,4,5,7$ as differences $x-y$
with $x\in A_1$ and $y\in A_2$. Reversing the order of the blocks gives
the same four residues once each.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=.79cm,y=.79cm]
\draw[thin] (-.5,-3.5) rectangle (3.5,.5);
\foreach \i in {0,2}{
 \draw[semithick] (\i-.40,-\i+.40) rectangle (\i+1.40,-\i-1.40);
}
\node at (-1,1) {$x\backslash y$};
\foreach \x [count=\i from 0] in {1,8,3,6}{
 \node at (-1,-\i) {$\x$};
 \node at (\i,1) {$\x$};
 \foreach \y [count=\j from 0] in {1,8,3,6}{
    \pgfmathtruncatemacro{\g}{mod(9+\x-\y,9)}
    \ifnum\g=0 \node at (\j,-\i) {--};
    \else
     \pgfmathtruncatemacro{\same}{(floor(\i/2)==floor(\j/2))}
     \ifnum\same=1
       \node at (\j,-\i) {$\mathbf{\g}$};
     \else
       \node at (\j,-\i) {$\g$};
     \fi
    \fi
 }
}
\begin{scope}[xshift=5.4cm,x=.69cm,y=.82cm]
  \node at (1.5,1.06) {$S$};
  \node at (5.5,1.06) {$U$};
  \draw[thin] (-1.95,-.48)--(7.5,-.48) (3.5,.55)--(3.5,-2.42);
  \node at (-1.27,0) {$g$};
  \node at (-1.27,-1) {$E(g)$};
  \node at (-1.27,-2) {$I(g)$};
  \foreach \g/\ext/\intcount [count=\j from 0] in
    {1/0/0,8/0/0,3/0/1,6/0/1,2/2/1,4/2/0,5/2/0,7/2/1}{
     \node at (\j,0) {$\g$};
     \node at (\j,-1) {$\ext$};
     \node at (\j,-2) {$\intcount$};
  }
\end{scope}
\end{tikzpicture}
\caption{The two $2\times2$ squares with thick borders on the left show the internal
differences, omitting $x=y$. The other two give the external differences.
On the right, $E$ is constant on $S$, while $I$ takes two values there.}\label{fig:diff}
\end{figure}

Figure~\ref{fig:diff} shows why the two conditions differ. Neither $1$ nor $3$ occurs as an external difference, and both belong to $S$. Yet $3$ occurs once as an internal difference, namely $6-3$, while $1$ never occurs. We now explain this discrepancy by counting differences between sets and examining how each set intersects its translates.
\subsection*{Difference multiplicities in the general case}

Let $n\ge 2$ and $2\le s\le n$. Suppose that $T_1,\ldots,T_s$ are
$n$-subsets of $G$ with $0\in T_i$ and $-T_i=T_i$ for all $i$, and
that $T_i,T_j$ tile $G$ whenever $i\ne j$. Set $A_i=T_i\setminus\{0\}$.

\begin{lemma}\label{lem:disjoint}
We have $\card{G}=n^2$ and, for $i\ne j$,
\[
 T_i\cap T_j=\{0\},\qquad
 (T_i-T_i)\cap(T_j-T_j)=\{0\}.
\]
\end{lemma}
\begin{proof}
The map $(x,y)\mapsto x-y$ from $T_i\times T_j$ to $G$ is bijective.
Only $(0,0)$ maps to zero. If $x-x'=y-y'$ with $x,x'\in T_i$ and
$y,y'\in T_j$, then $x-y=x'-y'$, so $x=x'$ and $y=y'$.
\end{proof}

\Needspace{8\baselineskip}
\begin{proposition}\label{prop:external}
The family $\A=\{A_1,\ldots,A_s\}$ is an EPDF with parameters
\[
 \bigl(n^2,s,n-1,(s-1)(s-2),s(s-1)\bigr).
\]
Its union $S$ generates $G$.
\end{proposition}
\begin{proof}
The blocks are disjoint by Lemma~\ref{lem:disjoint}. Fix $i\ne j$ and
write $g=x-y$ uniquely with $x\in T_i$ and $y\in T_j$. This representation
has $y=0$ exactly when $g\in T_i$, and $x=0$ exactly when $g\in -T_j=T_j$.
As in the subgroup case \cite[proof of Theorem~4.12(ii)]{HH}, removing zero gives
\begin{equation}\label{eq:pair}
 C_{ji}(g)=\card{\{(x,y)\in A_i\times A_j:x-y=g\}}=\begin{cases}
 0 & g\in T_i\cup T_j,\\
 1 & g\notin T_i\cup T_j.
 \end{cases}
\end{equation}
If $g\in A_h$, a pair contributes precisely when neither index is $h$. This leaves $(s-1)(s-2)$ ordered pairs. If $g\in U$, all $s(s-1)$ pairs contribute. Here
$\card U=(n-1)(n+1-s)>0$. Finally, $G=T_i-T_j$ lies in the subgroup
generated by $S$.
\end{proof}

\begin{proposition}\label{prop:internal}
Suppose at least one $T_i$ is a subgroup. Then $\A$ is a DPDF if and
only if every $T_i$ is a subgroup.
\end{proposition}
\begin{proof}
Fix $g\in A_i$. Since $g=g-0\in T_i-T_i$, Lemma~\ref{lem:disjoint} rules out representations of $g$ as an internal difference in any other block. Removing zero from $T_i$ eliminates exactly two pairs, $(g,0)$ and $(0,-g)$. Hence
\begin{equation}\label{eq:internal}
 I(g)=\card{T_i\cap(T_i+g)}-2\qquad(g\in A_i).
\end{equation}
For a subgroup $T_j$, this gives $I(g)=n-2$ throughout $A_j$. If $\A$ is a DPDF,
the same value holds throughout $S$. Equation~\eqref{eq:internal} then
gives $T_i+g=T_i$ for every $g\in T_i$, including zero. Each $T_i$
is closed under addition and negation, hence is a subgroup.

Conversely, if every $T_i$ is a subgroup, all nonzero internal differences
belong to $S$. The internal multiplicities are $n-2$ on $S$ and $0$ on $U$.
\end{proof}

\section{Cyclic groups of odd square order}\label{sec:cyclic}
When both blocks are closed under negation, we can reverse the construction of Section~\ref{sec:remove}. Adjoining zero recovers a tiling, just as in the example in $\Z_9$.

\begin{proposition}\label{prop:converse}
Let $\{A_1,A_2\}$ be an $(n^2,2,n-1,0,2)$-EPDF with $-A_i=A_i$ for
$i=1,2$. Then $A_1\cup\{0\}$ and $A_2\cup\{0\}$ tile $G$.
\end{proposition}
\begin{proof}
The map $(x,y)\mapsto(-y,-x)$ takes $A_1\times A_2$ bijectively onto $A_2\times A_1$ and preserves the difference $x-y$. For $g\ne0$, the number of pairs $(x,y)\in A_1\times A_2$
with $x-y=g$ is therefore $E(g)/2$, which is $1$ on $U$ and $0$ on $S$. Adjoining zero to both blocks adds
the differences in $A_1$ and $-A_2$ once each, together with a single
zero. Every element now occurs once. Negating the second coordinate
gives the assertion for sums.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)}]
Write $n=2h+1$ and take, in $G=\Z_{n^2}$,
\[
 T_1=\{-h,-h+1,\ldots,h\},\qquad T_2=n\Z_{n^2}.
\]
We obtain these sets from \cite[Proposition~2.12(ii)]{HH} by taking $k_1=k_2=n$ and translating the first set by $-h$.

Both sets contain zero and are closed under negation. For each $g\in G$, exactly one $x\in T_1$ is congruent to $g$ modulo $n$. Then $g-x\in T_2$, so $T_1$ and $T_2$ tile $G$. The subgroup $T_2$ has order $n$.
The set $T_1$ contains the generator $1$ but has only $n$ elements,
so it cannot be a subgroup. Propositions~\ref{prop:external}
and~\ref{prop:internal} give the result.
\end{proof}

For $n=3$ we recover $\{1,8\}$ and $\{3,6\}$ in $\Z_9$ from
\cite[Example~5.2(i)]{HJ24}. Their example of order $13$ lies outside this construction. For any odd $n\ge3$,
equation~\eqref{eq:internal} gives $I(1)=n-3$ and $I(n)=n-2$, since
$T_1$ overlaps its translate by $1$ in $n-1$ elements.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.24cm,y=.61cm,font=\normalsize]
 \draw[thin] (-1.55,.5)--(4.5,.5) (-.5,1.45)--(-.5,-4.5);
 \draw[dashed,semithick] (-.39,.4)--(.39,.4)--(.39,-1.57)--(4.42,-1.57)
  --(4.42,-2.43)--(.39,-2.43)--(.39,-4.4)--(-.39,-4.4)--cycle;
 \node at (-1,1) {$x\backslash y$};
 \foreach \j in {0,...,4}{
   \node at (\j,1) {$\the\numexpr5*\j\relax$};
   \foreach \i in {0,...,4}{
     \pgfmathtruncatemacro{\entry}{mod(23+\i-5*\j,25)}
     \ifnum\j=0 \node at (-1,-\i) {$\the\numexpr\i-2\relax$};\fi
     \node at (\j,-\i) {$\entry$};
   }
 }
\end{tikzpicture}
\caption{The entries are $x-y$ in $\Z_{25}$. Removing the outlined row and column
indexed by zero leaves one copy of each element of $U$. The opposite order
of the blocks gives a second copy.}\label{fig:cyclic}
\end{figure}

More generally, $T_1$ can be any complete set of representatives modulo $n$ that contains zero and is closed under negation. The only subgroup
of order $n$ in $\Z_{n^2}$ is $T_2$, which cannot represent all residues.
For each of the $h$ pairs of opposite nonzero residues, we have $n$ choices for one representative. Negation determines the other. This gives $n^h$ distinct subsets $T_1$ of the fixed group, some of which may yield isomorphic families.

\section{A graph and lines in the affine plane}\label{sec:plane}
Let $q\equiv1\pmod4$ be a prime power and let $\chi$ be the quadratic
character of $\F_q$, extended by $\chi(0)=0$. In $G=(\F_q^2,+)$ take
\[
 f(x)=x\chi(x)=x^{(q+1)/2},\qquad
 T=\{(x,f(x)):x\in\F_q\}.
\]
Here $\chi$ takes values in $\{0,1,-1\}\subseteq\F_q$. Since $-1$ is
a square, $f(-x)=-f(x)$, so $-T=T$. Write
\[
 L_a=\{(x,ax):x\in\F_q\}\quad(a\in\F_q),\qquad
 L_\infty=\{(0,y):y\in\F_q\}.
\]
The graph lies in $L_1\cup L_{-1}$. Since $\F_q^*$ contains both squares and nonsquares, we can choose nonzero points $u\in T\cap L_1$ and $v\in T\cap L_{-1}$. Their sum lies on neither line, since the lines meet only at zero. Thus $T$ cannot be an additive subgroup.

A direction is determined by $T$ if two distinct points of $T$ lie on
a line with that direction. The graph above determines $(q+3)/2$
directions \cite[Lemma~3.7]{Cs}. We count the remaining directions
directly using the permutation criterion in \cite[Section~1]{Ball}.

\begin{lemma}\label{lem:directions}
Exactly $(q-1)/2$ lines through zero tile $G$ with $T$. They are
$L_\infty$ and the lines $L_a$ with
\begin{equation}\label{eq:ratio}
 a\ne\pm1,\qquad (a-1)/(a+1)\text{ a nonzero square in }\F_q.
\end{equation}
\end{lemma}
\begin{proof}
For the vertical line $L_\infty$, the first coordinate of the sum determines the point on the graph, and the second determines the vertical displacement. For a finite slope $a$, expressing $(b,c)$ as
$(x,f(x))+(y,ay)$ amounts to solving
\[
 f(x)-ax=c-ab,\qquad y=b-x.
\]
Thus $T,L_a$ tile $G$ precisely when $x\mapsto f(x)-ax$ is a permutation.
Two distinct inputs have the same image exactly when the corresponding graph points lie on a line of slope $a$.

Let $P$ and $N$ be the sets of nonzero squares and nonsquares.
On $P$ and $N$, the map multiplies its argument by $1-a$ and $-1-a$, respectively. If either coefficient vanishes, a nonzero argument maps
to zero. Otherwise the images $(1-a)P$ and $(-1-a)N$ are the two
different cosets of $P$ exactly when the ratio $(1-a)/(-1-a)$ belongs
to $P$. This is \eqref{eq:ratio}. The change of variable
\[
 t=\frac{a-1}{a+1},\qquad a=\frac{1+t}{1-t}
\]
gives a bijection between the finite slopes in \eqref{eq:ratio} and $P\setminus\{1\}$. Adding the vertical line to these $(q-3)/2$ lines gives the required count.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(ii)}]
Choose any $s-1$ of the lines in Lemma~\ref{lem:directions} and take
$T$ as the remaining set. Any two distinct lines through zero are
complementary one-dimensional subspaces, hence tile $G$. All the
chosen lines are additive subgroups, whereas $T$ is not. Apply
Propositions~\ref{prop:external} and~\ref{prop:internal} with $n=q$.
\end{proof}

\begin{corollary}
For each pair $q,s$ in Theorem~\ref{thm:main}(ii), the same group admits two EPDFs with the stated parameters, exactly one of which is a DPDF.
\end{corollary}
\begin{proof}
Replace $T$ by a line through zero distinct from the $s-1$ chosen lines. Each pair still tiles the group. By Proposition~\ref{prop:external}, the EPDF parameters are unchanged. Proposition~\ref{prop:internal} gives a $(q^2,s,q-1,q-2,0)$-DPDF for the family of lines.
\end{proof}
Taking $\beta=1$, $e=q+1$, $u=1$ and $w=s$ in \cite[Theorem~4.9]{HJ23} gives the same family of lines. Viewing $\F_{q^2}$ as a plane over $\F_q$ identifies the multiplicative cosets of $\F_q^*$ with the sets of nonzero points on lines through the origin. The two families have different unions $S$, so their counts $E(g)$ may differ at individual elements $g$.

\subsection*{How many lines can be used?}
Let $V\subset\F_q^2$ contain zero and have size $q$. Suppose $V$ is not an additive subgroup. A line through zero tiles the plane with $V$ exactly when its direction is missing from $V$, since each of its $q$ translates must meet $V$ once. Taking a missing direction as vertical makes $V$ a graph. Fewer than $(q+3)/2$ determined directions would force $V$ to be a subgroup \cite[Theorem~1.1]{Ball}. Hence at most $(q-1)/2$ lines tile with $V$.

At equality, if $-V=V$, the whole configuration is linearly equivalent to ours. Indeed, Csajb\'ok \cite[Theorem~1.1]{Cs} gives an affine map taking $V$ to $T$. The image of zero is a centre of symmetry of $T$. Only $L_1$ and $L_{-1}$ contain at least three points of $T$, since any other line meets each at most once. Reflection about this centre permutes these two lines and fixes their intersection, zero. In odd characteristic the centre is therefore zero. The map is linear and carries the tiling lines to those of Lemma~\ref{lem:directions}.

\subsection*{An example with three blocks}
For $q=5$, the nonzero squares are $1$ and $4$. Only $t=4$ gives a finite slope, namely $a=0$. Thus the two lines in Lemma~\ref{lem:directions} are the coordinate axes. Removing zero from the axes and the graph of $x^3$ gives
\[
\begin{aligned}
 A_1&=\{(0,y):y\in\F_5^*\},\qquad
 A_2=\{(x,0):x\in\F_5^*\},\\
 A_3&=\{(1,1),(2,3),(3,2),(4,4)\}.
\end{aligned}
\]
\begingroup
\setlength{\intextsep}{6pt}
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=.68cm,y=.67cm,font=\small]
\foreach \shift in {0,7,14}{
 \begin{scope}[xshift=\shift*.68cm]
 \ifnum\shift=0
   \draw[step=1,line width=.18pt,dash pattern=on .4pt off 2.8pt] (0,0) grid (4,4);
 \fi
 \foreach \t in {0,...,4}{
  \node[below] at (\t,-.18) {$\t$};
  \node[left] at (-.18,\t) {$\t$};
 }
 \foreach \x in {0,...,4}{
  \foreach \y in {0,...,4}{
   \pgfmathtruncatemacro{\flag}{(\x==0 || \y==0 || mod(\x*\x*\x,5)==\y)}
   \ifnum\numexpr\x+\y\relax=0
     \draw[fill=white] (0,0) circle[radius=2.5pt];
   \else
     \ifnum\shift=0
       \ifnum\x=0
          \fill (0,\y) circle[radius=3.3pt];
       \else\ifnum\y=0
          \fill (\x-.09,-.10) rectangle (\x+.09,.10);
       \else\ifnum\flag=1
          \node at (\x,\y) {$\blacktriangle$};
       \else
          \fill (\x,\y) circle[radius=.85pt];
       \fi\fi\fi
     \else
       \ifnum\shift=14
         \pgfmathtruncatemacro{\countval}{{0,3,3,3,3, 3,0,2,0,1, 3,2,1,0,0, 3,0,0,1,2, 3,1,0,2,0}[5*\y+\x]}
         \node[fill=white,inner sep=1pt] at (\x,\y) {$\countval$};
       \else
       \ifnum\flag=1
         \node[fill=white,inner sep=1pt] at (\x,\y) {$\mathbf 2$};
       \else
         \node[fill=white,inner sep=1pt] at (\x,\y) {$6$};
       \fi
       \fi
     \fi
   \fi
  }
 }
 \draw[thick,rounded corners=2pt] (.58,-.41) rectangle (1.42,1.41);
 \end{scope}
}
\node at (2,4.8) {$\bullet\ A_1$\quad
 $\blacksquare\ A_2$\quad$\blacktriangle\ A_3$};
\node at (9,4.8) {$E((x,y))$};
\node at (16,4.8) {$I((x,y))$};
\end{tikzpicture}
\caption{Blocks in $\F_5^2$ (left), external counts (center) and internal
counts (right). Boxes mark $(1,0)$ and $(1,1)$. The open circle marks the origin.}\label{fig:plane}
\end{figure}\endgroup

In Figure~\ref{fig:plane}, $\card S=\card U=12$, giving $12\cdot2+12\cdot6=96$ external differences. The horizontal block gives $I((1,0))=3$. No block contains two points differing by $(1,1)$, so $I((1,1))=0$. Both elements lie in $S$. Thus this $(25,3,4,2,6)$-EPDF fails the DPDF condition, whereas the three lines in \cite[Example~4.8]{HJ23} give the same parameters with $I(g)=3$ throughout $S$.

\section{Application to AMD codes}\label{sec:amd}
\begin{theorem}\label{thm:error}
Let $\unif$ denote uniform encoding on each block of Section~\ref{sec:remove}. For every prior $\nu$ on the messages,
\begin{equation}\label{eq:value}
 \es(\unif)=\ew(\unif;\nu)=\frac{s-1}{n-1}.
\end{equation}
\end{theorem}
\begin{proof}
Since the destination blocks are disjoint, \eqref{eq:pair} gives
\[
 (n-1)p_i(\delta)=\sum_{j\ne i}C_{ij}(\delta)=
 \begin{cases}
 0 & \delta\in T_i,\\
 s-2 & \delta\in S\setminus A_i,\\
 s-1 & \delta\in U.
 \end{cases}
\]
Every offset in $U$ attains the same maximum for every message. Averaging over $\nu$ therefore leaves the maximum unchanged.
\end{proof}

The cyclic family in Theorem~\ref{thm:main}(i) has error $1/(n-1)$. Both three-block families above have error $(3-1)/(5-1)=1/2$, the same as the two-block example in Figure~\ref{fig:shift}.
\begingroup
\setlength{\intextsep}{5pt}
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1cm,y=.78cm,font=\small,>=stealth]
\foreach \k/\x/\y/\i/\j in {0/1/3/1/2,1/8/1/1/1,2/3/5/2/{\bot},3/6/8/2/1}{
 \begin{scope}[xshift=\k*3.22cm]
   \node at (0,1.5) {$\x\in A_{\i}$};
   \draw[->,semithick] (0,1.14)--(0,.39) node[midway,right] {$+2$};
   \node at (0,0) {$\y$};
   \node at (0,-.66) {$\Dec(\y)=\j$};
 \end{scope}
}
\draw[thin] (4.83,1.79)--(4.83,-.95);
\end{tikzpicture}
\caption{Adding $2$ in $\Z_9$ moves one point of each block to the other, so $p_1(2)=p_2(2)=1/2$.}
\label{fig:shift}\end{figure}\endgroup

\Needspace{19\baselineskip}
\section{Optimality of encoding distributions}\label{sec:opt}
\begin{theorem}\label{thm:minimax}
Fix the blocks of Section~\ref{sec:remove} and their decoder. Allow any distribution $P_i$ on $A_i$, including distributions that assign zero mass to some points. For every prior $\nu$,
\[
 \min_P\es(P)=\min_P\ew(P;\nu)=\frac{s-1}{n-1}.
\]
\end{theorem}
\begin{proof}
Fix a codeword $x\in A_i$. We obtain a lower bound by averaging over $U$. For each $j\ne i$, the $n-1$ offsets $y-x$ with $y\in A_j$ are distinct and avoid $T_i\cup T_j$ by \eqref{eq:pair}.

Fix $h\notin\{i,j\}$. There is a unique pair $(y,z)\in T_j\times T_h$ with $x=y-z$. Neither coordinate is zero since $x\notin T_j\cup T_h$. Thus exactly one difference $y-x=z$ lies in each of the $s-2$ blocks $A_h$. This leaves $n-1-(s-2)=n+1-s$ differences in $U$ for each destination.

Each offset sends $x$ to at most one block. Summing over the $s-1$ destinations gives
\begin{equation}\label{eq:average}
 \Pr_{\delta\sim\mathrm{Unif}(U)}[x+\delta\in S\setminus A_i]
 =\frac{(s-1)(n+1-s)}{(n-1)(n+1-s)}=\frac{s-1}{n-1}.
\end{equation}
This probability is independent of $x$ and $i$. Averaging over $P_i$ and then over $\nu$ gives the same value, so both maxima in \eqref{eq:game} are at least $(s-1)/(n-1)$. Uniform encoding attains both bounds by Theorem~\ref{thm:error}.
\end{proof}

\subsection{When does Theorem~\ref{thm:minimax} extend to other two-block EPDFs?}\label{sec:two}
Consider any $(n^2,2,n-1,0,2)$-EPDF $\{A,B\}$ in a finite abelian group $G$. We drop the tiling assumption of Section~\ref{sec:remove}. Write $A_1=A$, $A_2=B$, $k=n-1$, $S=A\cup B$, $U=G\setminus(S\cup\{0\})$ and
\[
 C(g)=C_{12}(g)=\#\{(x,y)\in A\times B:y-x=g\}.
\]
For $g\ne0$, the sum $E(g)=C(g)+C(-g)$ is zero on $S$ and two on $U$. Since $E(g)=E(-g)$, we have $-S=S$. Also $|U|=k^2$. Fix the decoder that accepts the two blocks and rejects elsewhere.
\begin{proposition}\label{prop:two}
For $n\ge3$ the following conditions are equivalent.
\begin{enumerate}
\item $-A=A$ and $-B=B$.
\item $C(g)=1$ for every $g\in U$.
\item The minimum of $\es(P)$ over encoding distributions $P$ is $1/k$.
\end{enumerate}
When these conditions hold, $\min_P\ew(P;\nu)=1/k$ for every prior $\nu$. Uniform encoding within each block is the unique minimizer of the strong error.
\end{proposition}
\begin{proof}
The equivalence of (ii) and (iii) corresponds to the two-block case of \cite[Theorem~4.12]{PS}. We give a direct proof because our decoder also accepts points of probability zero.

Assume (i). Negating both points gives $C(g)=C(-g)$. Their sum is two on $U$, so (ii) follows.

Conversely, assume (ii). Each difference from $A$ to $B$ occurs at most once. Put $M=\{x\in A:-x\in B\}$. If $a,b\in M$ are distinct, $(a,-b)$ and $(b,-a)$ give the same oriented difference. Hence $|M|\le1$.

Suppose $M=\{a\}$ and put $A_0=A\setminus\{a\}$ and $B_0=B\setminus\{-a\}$. Since $-S=S$, each of $A_0,B_0$ is closed under negation. Thus the pairs in $A_0\times B_0$ contribute equally at $g$ and $-g$. The remaining pairs give each element of $B_0-a$, $A_0-a$ and $\{-2a\}$ once. These sets are disjoint with union $(S-a)\setminus\{0\}$. Since $C(g)=C(-g)$, this union is closed under negation. Adding zero gives $S-a=S+a$, so $S+2a=S$.

Since $k\ge2$, choose $x\in A_0$ and $y\in B_0$. Now $x-2a\in S$. If $x-2a$ belonged to $B$, both $(x,x-2a)$ and $(a,-a)$ would give the difference $-2a$. Hence $x-2a\in A$, and similarly $y+2a\in B$. Thus $(x-2a,y)$ and $(x,y+2a)$ give the same difference $y-x+2a$. They are distinct since $a\ne-a$. This contradiction gives $M=\varnothing$, proving (i).

It remains to prove (ii) $\Leftrightarrow$ (iii). A minimum exists by continuity on a compact product of simplices. Every point can be translated into the other block, so $\es(P)$ is at least the largest point probability, hence at least $1/k$. Equality forces both distributions to be uniform. Under uniform encoding $\es=\max_g C(g)/k$. Since $C(g)+C(-g)=2$ on $U$, this maximum count is one exactly when (ii) holds.

Finally, each codeword has exactly $k$ offsets into the other block, all in $U$. Averaging over $U$ gives $k/|U|=1/k$ for every encoder and prior. Under (ii) uniform encoding attains this lower bound.
\end{proof}
Under (i), adjoining zero to both blocks yields a tiling by Proposition~\ref{prop:converse}. The hypothesis $n\ge3$ is necessary. In $\Z_4$ the blocks $\{1\},\{3\}$ satisfy (ii) and (iii) but fail (i).

\subsection{The same EPDF parameters can give different strong errors}\label{sec:families}
Table~\ref{tab:families} lists two families in $G=\Z_8\times\Z_2$ with different unions. Number the points within each block from left to right.
\begingroup
\setlength{\intextsep}{8pt}
\begin{table}[H]
\centering
\caption{Two families with EPDF parameters $(16,2,3,0,2)$.}\label{tab:families}
\begin{tabular}{ccc}
\toprule
Family & $A$ & $B$\\
\midrule
$1$ & $(0,1), (1,0), (7,0)$ & $(6,1), (4,0), (2,1)$\\
$2$ & $(0,1), (1,0), (5,1)$ & $(4,0), (7,0), (3,1)$\\
\bottomrule
\end{tabular}\end{table}
\endgroup

\paragraph{Difference counts.}
In family 1 the nine differences from $A$ to $B$ are distinct and cover $U$. In family 2 we have $C(g)=2$ on
\[
 H=\{(2,1),(3,0),(6,0),(7,1)\},
\]
$C((4,1))=1$ and $C(g)=0$ elsewhere. For this family, $H$, $-H$ and $\{(4,1)\}$ partition $U$. Thus in both families $E$ vanishes on $S$ and equals two on $U$. The internal count $I$ takes the values $0,2$ on $S$ in family 1 and $0,2,4$ on $U$ in family 2. Neither family is a DPDF.

\paragraph{Strong error.}
Both blocks of family 1 are closed under negation, so Proposition~\ref{prop:two} gives $\min_P\es(P)=1/3$. In family 2, every pair of points in the same block can be translated into the other block. For instance, adding $(3,0)$ to the first two points of $A$ gives $(3,1)$ and $(4,0)$, respectively.
\begingroup
\setlength{\intextsep}{8pt}
\begin{table}[H]
\centering
\caption{Offsets sending the indicated pair into the other block in family 2.}\label{tab:offsets}
\begin{tabular}{cccc}
\toprule
Direction & $\{1,2\}$ & $\{1,3\}$ & $\{2,3\}$\\
\midrule
$A\to B$ & $(3,0)$ & $(7,1)$ & $(2,1)$\\
$B\to A$ & $(1,1)$ & $(5,0)$ & $(2,0)$\\
\bottomrule
\end{tabular}\end{table}
\endgroup

Assign probabilities $w_1,w_2,w_3$ to the three points of either source block. Each weight occurs in two of the pairs in Table~\ref{tab:offsets}. The average pair sum is therefore $2/3$, so some pair has total mass at least $2/3$. No offset sends all three points into the other block since $E(g)\le2$. Uniform encoding therefore attains $\min_P\es(P)=2/3$ in family 2.

\paragraph{Dependence on the prior.}
For family 2 let $\nu=(p,1-p)$ and $m=\max\{p,1-p\}$. For a message of prior probability $m$, some offset moves a pair of total mass at least $2/3$. Thus $\ew(P;\nu)\ge 2m/3$ for every encoder. Under uniform encoding, each $g\ne0$ gives
\[
 p\,p_1(g)+(1-p)p_2(g)=\frac{pC(g)+(1-p)C(-g)}{3}
 \le \frac{mE(g)}{3}\le\frac{2m}{3}.
\]
Hence $\min_P\ew(P;\nu)=2m/3$. At $p=1/2$ both families have minimum weak error $1/3$, although their minimum strong errors differ by a factor of two.

\subsection{A lower bound for uniform encoding}
Theorem~\ref{thm:minimax} fixes the decoder and allows any encoding distribution. We now fix uniform encoding and allow the blocks to vary. Rounding the average bound $(s-1)/(n+1)$ of \cite[Corollary~4.3]{PS} up to a multiple of $1/(n-1)$ gives the following result. For $s=2$, see also \cite[Theorem~4.4]{PS}.
\begin{proposition}\label{prop:bound}
Let $n\ge2$. For any $s$ disjoint blocks of size $n-1$ in an abelian group of order $n^2$, uniform encoding satisfies $\es\ge(s-1)/(n-1)$ whenever $2\le s<(n+3)/2$.
\end{proposition}
\begin{proof}
Put $k=n-1$. For each source block $i$, group the $(s-1)k^2$ ordered pairs leading to other blocks by their $n^2-1$ possible nonzero differences. Rounding the average up to an integer gives
\[
 \es\ge\frac1k\left\lceil\frac{(s-1)k^2}{n^2-1}\right\rceil
 =\frac1k\left\lceil(s-1)-\frac{2(s-1)}{n+1}\right\rceil
 =\frac{s-1}{n-1}.
\]
The last step uses $0<2(s-1)/(n+1)<1$.
\end{proof}

Both constructions in Theorem~\ref{thm:main} attain this bound. In part~\textup{(i)} we have $s=2$, and in part~\textup{(ii)} we take $n=q$ and use $s\le(q+1)/2<(q+3)/2$. In both cases Theorem~\ref{thm:error} gives strong error $(s-1)/(n-1)$ under uniform encoding.

\section{Uniqueness for the strong error}\label{sec:unique}
Return to the fixed decoder of Theorem~\ref{thm:minimax}. Write $k=n-1$, $r=s-1$ and, for $x\in A_i$, put
\[
 D_x=\{y-x:y\in S\setminus A_i\}.
\]
For each message $i$, let $M_i$ be the matrix with rows indexed by $\delta\in U$, columns indexed by $x\in A_i$, and entry $1$ if $\delta\in D_x$ and $0$ otherwise. Each row has sum $r$ by \eqref{eq:pair}, and each column has sum $d=r(k-r+1)$ by the count in \eqref{eq:average}.

\paragraph{A rank criterion.}
Uniform encoding uniquely minimizes the strong error if and only if every $M_i$ has full column rank over $\mathbb R$. Indeed, for each $i$ the entries of $M_iP_i$ have average $r/k$. If $\max_{\delta\ne0}p_i(\delta)\le r/k$ for this message, every entry must equal $r/k$. Full column rank then forces $P_i$ to be uniform. Conversely, any nonzero vector in the kernel of $M_i$ has coordinate sum zero since $d>0$. Adding a sufficiently small multiple of this vector to the uniform distribution on $A_i$ preserves positivity and all probabilities $p_i(\delta)$ on $U$. On $S$ the uniform probabilities are at most $(r-1)/k$, so the perturbed probabilities remain below $r/k$. This gives a second optimum.

\subsection{A bound in terms of the largest point probability}
Let $w=\max_i\max_{x\in A_i}P_i(x)$. Translating a point of mass $w$ into another block gives $\es(P)\ge w$ \cite[proof of Theorem~4.4]{PS}. For $r>1$ this leaves open whether a nonuniform distribution can attain $r/k$.

\begin{theorem}\label{thm:unique}
For the fixed decoder of Section~\ref{sec:remove} and any encoding distributions,
\begin{equation}\label{eq:excess}
 \es(P)-\frac{r}{k}\ \ge\
 \frac{k-r(r-1)}{k-r+1}\left(w-\frac1k\right).
\end{equation}
In particular, if $n-1>(s-1)(s-2)$, uniform encoding is the unique minimizer of the strong error. For $s=3$, the strong error is the largest total mass of two distinct points in the same block. In this case equality in \eqref{eq:excess} is attainable for every $w\in[1/k,1]$.
\end{theorem}
\begin{proof}
Choose $x\in A_i$ with $P_i(x)=w$. For each $x'\in A_i\setminus\{x\}$ we claim that
\[
 |D_x\cap D_{x'}|=r(r-1).
\]
Indeed, a common offset sends $x,x'$ to points $y,y'$ with $y-y'=x-x'$. By Lemma~\ref{lem:disjoint} the two destinations cannot lie in the same block. For each ordered pair of distinct destination blocks $A_j,A_h$ with $j,h\ne i$, the nonzero difference $x-x'$ lies outside $T_j\cup T_h$ by the same lemma. Equation~\eqref{eq:pair} gives exactly one pair $(y,y')$, hence one offset.

Put $b=r(r-1)$. Summing over the $rk$ offsets in $D_x$ gives
\[
 \sum_{\delta\in D_x}p_i(\delta)=rk\,w+b(1-w).
\]
Exactly $rk-d=b$ of these offsets lie in $S$. By \eqref{eq:pair} each moves at most $r-1$ points of $A_i$ to other blocks, so its contribution is at most $(r-1)w$. The other $d$ offsets therefore satisfy
\[
 d\,\es(P)\ge\sum_{\delta\in D_x\cap U}p_i(\delta)
 \ge rk\,w+b(1-w)-b(r-1)w.
\]
Dividing by $d$ gives \eqref{eq:excess}. A positive coefficient forces $w=1/k$ at the optimum, and then every point has mass $1/k$.

For $s=3$, any two points in a block share two offsets. By \eqref{eq:pair}, no offset moves more than two points to other blocks. This proves the pair-sum formula. With $w$ fixed, the minimum is $w+(1-w)/(k-1)$ by \eqref{eq:excess}. To attain it, assign one point mass $w$, distribute the remainder equally within its block and use uniform encoding elsewhere.
\end{proof}

For the three blocks in Figure~\ref{fig:plane}, raising $w$ from $1/4$ to $1/2$ raises the minimum strong error from $1/2$ to $2/3$. For example, give one block the distribution $(1/2,1/6,1/6,1/6)$.

\newpage
\subsection{Using all the lines in Lemma~\ref{lem:directions}}\label{sec:endpoint}
At $s=(q+1)/2$ we have $k=2r=q-1$. The optimal strong error is $1/2$, but the coefficient in \eqref{eq:excess} is negative for $q\ge9$. We prove uniqueness directly from the ranks of the matrices $M_i$. The following lemma handles a source block on a line.

\begin{lemma}\label{lem:scale}
Let $\F_q$ have odd characteristic $p$, and suppose $D\subset\F_q$ has size $r\le(q-1)/2$ with $p\nmid r$. If $h:\F_q^*\to\mathbb R$ satisfies
\begin{equation}\label{eq:scale}
 \sum_{a\in D}h\bigl(b(a-c)\bigr)=0
 \qquad(b\in\F_q^*,\ c\in\F_q\setminus D),
\end{equation}
then $h=0$.
\end{lemma}
\begin{proof}
Suppose there is a nonzero solution. The system has integer coefficients, so row reduction and clearing denominators give a nonzero integer solution $h$. All dilations $t\mapsto h(ut)$ with $u\ne0$ are solutions. Hence so is
\[
 H(t)=\sum_{u\in\F_q^*}h(u)h(ut).
\]
We have $H(1)>0$ and $H(t)=H(t^{-1})$ by a change of variable. Divide all values by their greatest common divisor and reduce modulo $p$. This gives a nonzero solution over $\F_q$ with the same symmetry.

Interpolate this solution on $\F_q^*$ as $\sum_{j=0}^{q-2}a_jt^j$. Since $t^{q-1}=1$, uniqueness of interpolation gives $a_j=a_{q-1-j}$ for $1\le j\le q-2$. Thus $a_j\ne0$ for some $0\le j\le(q-1)/2$. For each $c\notin D$, the left side of \eqref{eq:scale} is now a polynomial in $b$ of degree at most $q-2$ vanishing at all $q-1$ nonzero elements. Its coefficient of $b^j$ gives
\[
 \sum_{a\in D}(a-c)^j=0.
\]
The left side, as a polynomial in $c$, has leading coefficient $(-1)^jr\ne0$, yet has $q-r>j$ roots, a contradiction.
\end{proof}

\paragraph{Application to lines.} Take $r+1$ distinct lines through zero and remove zero from each. Choose coordinates so that the source line is horizontal and the others are $x=ay$ for $a\in D$. The offsets in $U$ are $(cb,b)$ with $b\ne0$ and $c\notin D$. For each such offset, $(x,0)+(cb,b)$ lies on $x=ay$ exactly when $x=b(a-c)$. Thus \eqref{eq:scale} is the kernel equation for $M_i$. Under the hypotheses of Lemma~\ref{lem:scale}, uniform encoding is therefore the unique minimizer of the strong error.

\newpage
\begin{theorem}\label{thm:endpoint}
Let $q\equiv1\pmod4$ be a prime power and $s=(q+1)/2$. Fix the decoder for the family in Theorem~\ref{thm:main}\textup{(ii)} or for the nonzero points of any $s$ distinct lines through the origin. For each message $i$,
\[
 \max_{\delta\ne0}p_i(\delta)\le\tfrac12
 \quad\Longleftrightarrow\quad P_i\text{ is uniform on }A_i.
\]
Thus uniform encoding uniquely minimizes the strong error, and the minimum is $1/2$.
\end{theorem}
\begin{proof}
For either family, Theorem~\ref{thm:error} gives equality for every message under uniform encoding. For lines alone, $2r=q-1$ implies $p\nmid r$, so Lemma~\ref{lem:scale} gives full column rank as above. For the graph and all its admissible lines, the assertion follows from Theorem~\ref{thm:subsets} below, which we prove independently.
\end{proof}

\subsection{The graph with any selection of lines}\label{sec:subsets}
Selecting fewer lines changes both the destination blocks and the set $U$ of offsets. In particular, the new matrices $M_i$ need not be submatrices of the old ones. For $q\ge9$, we prove full column rank using only offsets that remain in $U$ for every selection.

\begin{theorem}\label{thm:subsets}
Let $q\equiv1\pmod4$ be a prime power. Take the graph in Section~\ref{sec:plane} and any $r$ of the lines in Lemma~\ref{lem:directions}, where $1\le r\le(q-1)/2$. Remove zero from each set and fix the resulting decoder. For every message $i$,
\[
 \max_{\delta\ne0}p_i(\delta)\le\frac{r}{q-1}
 \quad\Longleftrightarrow\quad P_i\text{ is uniform on }A_i.
\]
In particular, uniform encoding uniquely minimizes the strong error.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:error} gives the reverse implication. For $q=5$ the inequality $q-1>r(r-1)$ holds for both choices of $r$, so Theorem~\ref{thm:unique} gives the forward implication by encoding the other messages uniformly. Assume $q\ge9$. By the rank criterion it suffices to show that each $M_i$ has trivial real kernel.

Write $Q,N$ for the nonzero squares and nonsquares. Apply the change of coordinates
\[
 (x,y)\longmapsto ((x+y)/2,(x-y)/2).
\]
The graph block becomes $(Q\times\{0\})\cup(\{0\}\times N)$. The other blocks are the punctured lines of slopes in some $R\subseteq Q$, with $|R|=r$. Indeed, the line of slope $t$ in the new coordinates has original direction $(1+t,1-t)$. For $t=-1$ this is vertical, and otherwise the ratio in \eqref{eq:ratio} is $-t\in Q$.

All offsets with coordinates in opposite square classes lie in $U$, regardless of $R$. For a graph source we combine these offsets with the unused points on the two axes. For a line source the offsets in opposite classes alone suffice.

\newpage
\emph{The graph as source.}
Write a kernel vector as $f$ on $Q$ and $g$ on $N$, extending each by zero to $\F_q$. The offsets $(0,v)$ with $v\in Q$ and $(u,0)$ with $u\in N$ lie in $U$. On these axes the kernel equations give, respectively,
\begin{equation}\label{eq:axes}
 \sum_{t\in R}f(v/t)=0,\qquad \sum_{t\in R}g(tu)=0.
\end{equation}
Both identities hold for all $v,u\in\F_q$ by the support restrictions. Summing them gives $\sum f=\sum g=0$ since $r>0$.

For nonzero $u,v$ in opposite square classes, $(u,v)\in U$. The source points sent to the line of slope $t$ have horizontal coordinate $v/t-u$ or vertical coordinate $tu-v$. Thus
\begin{equation}\label{eq:mixed}
 \sum_{t\in R}\bigl(f(v/t-u)+g(tu-v)\bigr)=0.
\end{equation}
Fix $u\ne0$ and let $C$ be the opposite square class. Sum over $v\in C$ and substitute $v=tw$ separately for each $t$. Since $tC=C$, the result is
\[
 r\sum_{w\in C}f(w-u)+\sum_{w\in C}\sum_{t\in R}g(t(u-w))=0.
\]
The double sum vanishes by \eqref{eq:axes}. Similarly, fixing $v$ and substituting $u=w/t$ in the sum over the opposite class eliminates $f$. Thus each $h\in\{f,g\}$ satisfies
\[
 \sum_{x:\,\chi(x+u)=-\chi(u)}h(x)=0\qquad(u\ne0).
\]

Let $K=(\chi(x+u))_{u,x\in\F_q}$ with real entries. The other nonzero class contributes $-h(-u)$ since $\sum h=0$ and the two classes omit only $x=-u$. Hence $|(Kh)(u)|=|h(-u)|$. This also holds at zero because $h$ is supported on a single square class and has sum zero.

Each column of $K$ has squared norm $q-1$. For $x\ne y$, the ratios $(u+x)/(u+y)$ run through $\F_q\setminus\{1\}$ as $u$ runs through $\F_q\setminus\{-y\}$, so the inner product of the two columns is $-1$. Writing $J$ for the all-ones matrix, we get
\[
 \|h\|^2=\|Kh\|^2=h^\mathsf{T}(qI-J)h=q\|h\|^2.
\]
Thus $f=g=0$.

\newpage
\emph{A line as source.}
Divide the second coordinate by the source slope. This preserves the graph block and replaces $R$ by a subset of $Q$ containing $1$. The source is now $y=x$. We use only offsets $(bz,b)$ with $z\in N$ and $b\ne0$. They lie in $U$ because their coordinates are in opposite square classes.

For a source point $(x,x)$ to land on the line of slope $t\in R\setminus\{1\}$ we need $x+b=t(x+bz)$. To land on the graph we need $x=-b$ or $x=-bz$. Put
\[
 y=y(z)=\frac1{z-1},\qquad L_t(z)=\frac{tz-1}{t-1},\qquad a=b(1-z).
\]
Then $b=-ay$, and the line destinations require $x=ayL_t(z)$. The two candidates on the graph are $(-a,0)$ and $(0,a)$, of which exactly one belongs to the graph block. A kernel vector $h$ on $\F_q^*$ therefore satisfies
\begin{equation}\label{eq:linekernel}
 \sum_{t\in R\setminus\{1\}}h(ayL_t(z))+
 \begin{cases}h(ay)&a\in Q,\\h(ayz)&a\in N\end{cases}=0
 \quad(z\in N,\ a\ne0).
\end{equation}
For each fixed $z$, the parameter $a$ runs through $\F_q^*$ as $b$ does. All arguments are nonzero. In particular, $tz\in N$, so $L_t(z)\ne0$.

\emph{Reduction to a single exponent.}
Set $\ell=(q-1)/2=2d$ and let $\gamma$ generate $Q$. The real solution space of \eqref{eq:linekernel} is invariant under $(Th)(x)=h(\gamma x)$, since replacing $a$ by $\gamma a$ preserves its square class. It contains no nonzero fixed vector. Indeed, such a vector has the form $h(x)=A+B\chi(x)$. Adding the equations for a square and a nonsquare $a$ gives
\[
 2rA+2B\chi(y)=0.
\]
Replacing $z$ by $z^{-1}$ reverses $\chi(y)$ since $y(z^{-1})=-zy(z)$. Thus $A=B=0$ over $\mathbb R$.

Suppose a nonzero real solution exists. Row reduction and clearing denominators give a nonzero integer solution. The group $\Lambda$ of all integer solutions is free abelian as a subgroup of $\mathbb Z^{q-1}$. The map $T$ acts on $\Lambda$ and $I+T+\cdots+T^{\ell-1}=0$ since this sum takes values in the fixed space. On the real span of $\Lambda$, $T$ is orthogonal because it permutes coordinates. Its eigenvalues, with multiplicities, are therefore closed under inversion.

The order of these steps matters when $p=\operatorname{char}\F_q$ divides $r$. We have excluded the fixed vectors over $\mathbb R$, where $r$ is nonzero. We will reduce the integer solutions modulo $p$ without assuming that every solution in characteristic $p$ lifts to characteristic zero.

\newpage
Reduction embeds $\Lambda/p\Lambda$ in $\F_p^{q-1}$, since dividing a solution with all entries divisible by $p$ by $p$ again gives an integer solution. Extend scalars to $\F_q$. The resulting nonzero space consists of solutions of \eqref{eq:linekernel} over $\F_q$. The characteristic polynomial of $T$ in an integral basis reduces modulo $p$, so its roots are still paired under inversion. Indeed, the reciprocal polynomial agrees with the original up to sign over $\mathbb Z$.

Since $T^\ell=I$, all eigenvalues lie in $Q$. The sum of powers of $T$ excludes $1$ because $p\nmid\ell$. By inversion we can choose an eigenvalue $\gamma^j$ with $1\le j\le d$. For the corresponding nonzero solution, $h(x)/x^j$ is constant on each square class. Hence, now over $\F_q$,
\[
 h(x)=x^j(A+B\chi(x)),\qquad \chi(x)=x^\ell.
\]

\emph{A polynomial on the nonsquares.}
Divide \eqref{eq:linekernel} by $(ay)^j$ and add the two equations for opposite square classes of $a$. The character terms from the lines cancel because $\chi(a)$ changes sign. The two graph arguments have the same character $\chi(y)$, since $ayz$ occurs for nonsquare $a$. Since $\chi(z)=-1$ and $\chi(y)=\chi(1-z)$, we obtain
\begin{equation}\label{eq:polyn}
 P(z):=-A\Bigl(2\sum_{t\in R\setminus\{1\}}L_t(z)^j+1+z^j\Bigr)
 = B\chi(1-z)(1+z^j)\qquad(z\in N).
\end{equation}
If $B=0$, subtracting the two normalized equations gives $A(1-z^j)=0$ throughout $N$, impossible since $j<|N|$. Thus $B\ne0$.

Since $\chi(1-z^{-1})=-\chi(1-z)$ on $N$, the polynomial $P(z)+z^jP(1/z)$ vanishes there. Its degree is at most $j$, so it vanishes identically and $P(1)=0$. Squaring \eqref{eq:polyn} shows that
\[
 P(z)^2-B^2(1+z^j)^2
\]
is divisible by $z^{2d}+1$, whose roots are precisely $N$. Its value at $1$ is $-4B^2\ne0$. Its degree is at most $2j\le 2d$, so $j=d$ and the quotient is $-2B^2$. It follows that $P(z)^2=-B^2(1-z^d)^2$, so $P(z)=C(1-z^d)$ for some nonzero $C$, as $-1$ is a square.

For $z\in N$, $z^{2d}=-1$ gives $(1-z^d)/(1+z^d)=-z^d$. Hence $(1-z)^{2d}+(C/B)z^d$ vanishes on $N$ and must be a multiple of $z^{2d}+1$. But its linear coefficient is $-2d\ne0$ since $d\ge2$ and $p\nmid 2d$. This contradiction proves the claim.
\end{proof}

\paragraph{Formal verification.}
We verified Theorem~\ref{thm:unique}, Lemma~\ref{lem:scale} and Theorems~\ref{thm:endpoint} and~\ref{thm:subsets} in Lean 4.33.0 with Mathlib. For Theorem~\ref{thm:subsets}, the formal proof pairs the exponents $j$ and $\ell-j$ using finite field power sums and the symmetry of the matrix with entries $\sum_{u\in Q}h(ua)h(ub)$.

\newpage

\subsection{Nonuniform optima for families of lines}\label{sec:lines}
Let $q\ge7$ be a prime power with $q\equiv3\pmod4$. We construct a family of $s=q-2$ lines with nonuniform optimal encoders. It is a DPDF by Proposition~\ref{prop:internal}.

Let $Q$ be the nonzero squares. Since $1+Q$ has size $|Q|$ and omits $0$ and $1$, it contains a nonsquare $t$. Set $B=\{0,1,t\}$. Remove zero from the horizontal line and from $x=ay$ for $a\in\F_q\setminus B$. On the horizontal block put
\[
 P_1((x,0))=\frac{1+\alpha\chi(x)}{q-1},\qquad
 0<\alpha\le\frac1{q-4},
\]
where $\chi$ is the real quadratic character. Use uniform encoding on all other blocks.

Each $\delta\in U$ has the form $(cb,b)$ with $c\in B$ and $b\ne0$. It moves $(x,0)$ to another block iff $x/b+c\notin B$. The two excluded nonzero values of $x/b$ are
\[
 \begin{array}{c|ccc}
 c&0&1&t\\ \hline
 \text{square}&1&t-1&-t\\
 \text{nonsquare}&t&-1&1-t
 \end{array}
\]
since $-1$ is a nonsquare. Scaling by $b$ preserves the balance between squares and nonsquares. Thus $p_1(\delta)=(q-3)/(q-1)$ on $U$. On $S$ at most $q-4$ points contribute, giving $p_1(\delta)\le(q-4)(1+\alpha)/(q-1)\le(q-3)/(q-1)$. Every such encoder therefore minimizes the strong error and, since $\ew(P;\nu)\le\es(P)$, the weak error for every prior (Theorem~\ref{thm:minimax}).

\begin{samepage}
\section{Conclusion}
Extending the tiling of $\Z_9$ to $\Z_{n^2}$ for odd $n\ge3$ and removing zero answers Open Problem~6.3 with multiplicities $0$ and $2$. In the plane, replacing the graph by a line yields a DPDF with the same external multiplicities and minimum strong error.
\par\nopagebreak[4]
For the graph and any $r\ge1$ admissible lines, uniform encoding uniquely minimizes the strong error at $r/(q-1)$. For $q\ge9$ the same offsets prove uniqueness for every choice of lines, even when the characteristic divides $r$.
\par\nopagebreak[4]
For lines alone, Lemma~\ref{lem:scale} gives uniqueness when $s\le(q+1)/2$ and the characteristic does not divide $s-1$. For $q\ge7$ with $q\equiv3\pmod4$, Section~\ref{sec:lines} gives $q-2$ lines admitting a continuous family of nonuniform minimizers.
\par\end{samepage}

\clearpage
\begingroup
\linespread{1.28}\selectfont

\endgroup
\end{document}